\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{url}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Bellman's lost-in-a-forest problem for every rhombus},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}

\theoremstyle{remark}

\title{Bellman's lost-in-a-forest problem for every rhombus}
\author{Vamshi Jandhyala}
\date{Preprint v1, 1 January 2027; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
A hiker is lost in a forest of known shape and size but unknown position and orientation. Bellman asked for the
shortest path that is certain to reach the boundary. For a convex forest this is the shortest curve that fits in the
interior under no rigid motion. We determine this escape length for every rhombus. For an acute angle of at least
$60^\circ$ the answer is the long diagonal, by the theorem of Finch and Wetzel on fat forests; the $30^\circ$
rhombus was settled in December 2026 by Amano. Here the acute angle $\alpha$ ranges over all of $(0^\circ,60^\circ]$.
For a rhombus the answer is the same with or without reflections. On $[4.823^\circ,60^\circ]$ the answer is one of
seven explicit prescriptions (straight links and unit circular arcs, determined by one to three real equations),
separated by nine changes whose locations are known to at least eight decimal places in degrees, among them an
equilateral V on $[\alpha_6,30^\circ]$, $\alpha_6\approx9.6282186^\circ$, with length $2\sin\alpha\,\sec(30^\circ-\alpha/2)$. Below $4.823^\circ$ the
answer is the least of finitely many explicit values at real roots of systems in at most six unknowns, a list whose
size is bounded independently of $\alpha$; the optimal path changes from four links to eight links and two arcs at a
certified angle $4.79621277094^\circ$, and the number of links of the optimal paths given by the formula grows
without bound as $\alpha\to0$, so the prescription changes infinitely often. Divided by the width $\sin\alpha$, the escape
length tends to Zalgaller's constant $2.2782916\ldots$ for the unit strip. Every lower bound comes from one
positive-variation inequality and a finite measure on directions (a measure form of Amano's weighted-width bound,
close in spirit to the summation-by-parts ledger of Temerev and Doria), and every upper bound is an explicit path. The
proof is computer-assisted. Every certificate was checked a second time by code written from the proof text alone,
reusing the integer weight files only as data, and every numerical inequality of the small-angle proof was
recertified; the global exclusions at the small-angle sample angles were rerun, not recertified.
\end{abstract}

\section{The problem}

Bellman~\cite{Bellman} asked in 1956 for the shortest path guaranteed to lead out of a forest whose shape and size
are known when the starting point and direction are not. For a convex forest $K$ the answer is the escape length
$E(K)$, the infimum of the lengths of curves that fit in the interior of $K$ under no rigid motion. Finch and
Wetzel~\cite{FW} surveyed the problem in 2004. They proved that the escape length of a \emph{fat} forest is its
diameter (their Theorem~4), using the result of Poole and Gerriets~\cite{PG} that every arc of length one fits in a
$60^\circ$ rhombus of long diagonal one. A rhombus of side one and acute angle $\alpha\ge60^\circ$ is fat: its long diagonal is a
diameter, and the $60^\circ$ rhombus with that diagonal lies inside it, because its sides make $30^\circ\le\alpha/2$
with the diagonal at the acute corners. So $E=2\cos(\alpha/2)$ for $\alpha\ge60^\circ$. At the other extreme, the
forest of width one bounded by two parallel lines has escape length $2.27829164\ldots$, found by
Zalgaller~\cite{Zalgaller} in 1961 (see~\cite{FW}).

In December 2026 Amano~\cite{Amano} proved that the rhombus of side one and angle $30^\circ$ has escape length
$\sqrt6-\sqrt2$, and left the angles between $30^\circ$ and $60^\circ$ open. Several ingredients used here are in his
paper: the restatement of escape by the widths of two strips (his Lemma~2), the equilateral V as the escape path at
$30^\circ$, and a lower bound of the length by a weighted sum of widths whose weights are the sides of a centrally
symmetric polygon in a half-disc (his Lemma~4). Temerev and Doria~\cite{TD} solved the golden gnomon with a weighted
family of support inequalities, bounded by the length through summation by parts over the support contacts in the
order the path reaches them, while a balanced running sum stays in the unit disc (their Lemmas~4.2 and~4.4). The
measure bound of Section~\ref{sec:method} is an analogue: its partial sums run over directions in angular order, as
prefixes and suffixes of a semicircle, not over contacts in the order of traversal, and it allows arbitrary measures
and independent contacts on the two sides. Deng computed numerical
escape paths for unit-side rhombi at sixteen angles between $10^\circ$ and $80^\circ$~\cite{Deng2}, without lower
bounds. At $10^\circ$, $20^\circ$, $30^\circ$ and $60^\circ$ his values agree with ours to the six places he prints; at
the ten angles from $40^\circ$ to $58^\circ$ his paths are longer than ours, by $7\times10^{-6}$ to $5\times10^{-5}$. The companion note~\cite{PaperA} treats every right triangle by the same method; for triangles under
direct motions see also the concurrent manuscript~\cite{Kumori}.

This note determines $E$ for every rhombus with acute angle $\alpha\in(0^\circ,60^\circ]$. As far as we found in
a literature search dated 1 January 2027 (arXiv, citing works, MathOverflow, Mathematics Stack Exchange), no
earlier work settles any angle other than $30^\circ$ and the fat range. Together with the fat case,
the escape length of every rhombus is known. Figure~\ref{fig:paths} shows six of the answers.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{fig_paths.pdf}
\caption{Shortest escape paths for six rhombi, in width units (lengths divided by $\sin\alpha$, so the rhombus is
the intersection of two strips of width one whose normals differ by $\alpha$). From $50^\circ$ down to $1^\circ$: a
polygon with two arcs and a horizontal join, a four-segment polygon, the equilateral V, a path with two corners and an
arc on each side, a four-segment polygon whose base is pinned, and a path of 38 straight links and four short unit arcs. The shapes
differ by little; the length differences are in the printed values. Dots mark the ends.}
\label{fig:paths}
\end{figure}

\section{Results}

Throughout, the rhombus $R_\alpha$ has side one and acute angle $\alpha$, angles in formulas are in radians, and $D$
denotes one degree. Lengths are measured in \emph{width units}: $M(\alpha)=E(R_\alpha)/\sin\alpha$. Put
\[
 a=\alpha,\quad b=\frac\pi2-\frac a2,\quad S=\sin b,\quad C=\cos b,\quad
 u_t=(\cos t,\sin t),\quad n_t=(-\sin t,\cos t),
\]
and, for a trial direction $t$,
\[
 q(t)=\tan\frac{b-t-a}2,\qquad T(t)=(X,Y)=u_b-q\,n_b,\qquad Q=(2X,0),
\]
and for directions $z<w$, $I(z,w)=u_w-\tan\tfrac{w-z}2\,n_w$.
For $0<w-z<\pi$ the position vector of $I(z,w)$ has projection
$\cos(t-(z+w)/2)/\cos((w-z)/2)\ge1$ on every direction $t\in[z,w]$, with equality exactly at the two ends.

\begin{theorem}[computer-assisted]\label{thm:main}
For every $\alpha\in(0^\circ,60^\circ]$ the escape length of $R_\alpha$, with or without reflections, is
$E(R_\alpha)=\sin\alpha\;M(\alpha)$, where $M$ is given by Table~\ref{tab:ranges}. On each range of the table the value is
the stated expression at the root of the stated equations selected by a certified enclosure; at each change of
prescription the two adjacent prescriptions give the same value. Below $4.823^\circ$ the value is given by the finite root
formula~\eqref{eq:E} of Section~\ref{sec:small}.
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{2.6cm}p{6.4cm}p{5.2cm}@{}}
\toprule
Range of $\alpha$ & $M=E/\sin\alpha$ & Path (proof section) \\
\midrule
$[\alpha_{8},60^\circ]$ & $2\bigl(2\sin d+\bar a-y+\cos\bar a/S\bigr)$, system \eqref{eq:r1arc} & arcs, join from $\alpha_{10}$ (rh1.md) \\
$[30^\circ,\alpha_{8}]$ & $2\bigl(2\sin d+\cos y/S\bigr)$, system \eqref{eq:r1two} & two segments per half (rh1.md)\\
$[\alpha_{6},30^\circ]$ & $2\sec(\pi/6-a/2)$ & equilateral V (rh1.md, rh2.md) \\
$[\alpha_{4},\alpha_{6}]$ & $2F(v,d_0,w)$, stationary point of \eqref{eq:F} & arc, extra corners below $\alpha_{5}$ (rh2.md, rh3.md)\\
$[\alpha_{3},\alpha_{4}]$ & $2P(p)$, $P'(p)=0$ & stationary polygon (rh3.md) \\
$[\alpha_{2},\alpha_{3}]$ & $2P(f)$, $B(f)=0$ & polygon with pinned base (rh3.md) \\
$[4.823^\circ,\alpha_{2}]$ & $2G(r)$, $G'(r)=0$ & widened polygon (rh3.md, rh5.md) \\
$(0,4.823^\circ]$ & formula~\eqref{eq:E} divided by $\sin\alpha$ & change at $\alpha_1$; $n$ gaps per side, $n\to\infty$ (rh6.md) \\
\bottomrule
\end{tabular}
\caption{The escape length of the rhombus with side one and acute angle $\alpha$, in width units. The changes
$\alpha_i$ are listed in Table~\ref{tab:changes}; the systems are in Section~\ref{sec:ranges}.}
\label{tab:ranges}
\end{table}

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Change & Bracket (degrees) & Event as $\alpha$ increases \\
\midrule
$\alpha_{1}$ & $(4.79621277093568988,\ 4.79621277093568990)$ & eight links and two arcs give way to four links \\
$\alpha_{2}$ & $(5.96231165,\ 5.96231166)$ & the two gaps on each side stop moving apart \\
$\alpha_{3}$ & $(6.68235328,\ 6.68235329)$ & the base stops constraining the polygon \\
$\alpha_{4}$ & $(8.02600023,\ 8.02600024)$ & the arc path ties the polygon and takes over \\
$\alpha_{5}$ & $(8.73171960,\ 8.73171961)$ & the extra corner before each arc disappears \\
$\alpha_{6}$ & $(9.62821864,\ 9.62821865)$ & the equilateral V ties the arc path and takes over \\
$\alpha_{7}$ & $30$ exactly & each arm of the V splits into two segments \\
$\alpha_{8}$ & $36.374099323568$ (rounded) & circular arcs appear \\
$\alpha_{9}$ & $40.955197931277$ (rounded) & the extra corner disappears ($p=x$) \\
$\alpha_{10}$ & $45.942754469527$ (rounded) & a horizontal join starts to grow ($x=30^\circ$) \\
$60$ & exactly & the long diagonal takes over (fat forests~\cite{FW}) \\
\bottomrule
\end{tabular}
\caption{Changes of prescription on $[4.823^\circ,60^\circ]$, and the certified change $\alpha_1$ of formula~\eqref{eq:E}. The rounded values are the unique roots of $Y=1$, $F(p)=0$
and $F(30^\circ)=0$ in the notation of Section~\ref{sec:large}, in the certified brackets $(36^\circ,37^\circ)$,
$(40^\circ,41^\circ)$, $(45^\circ,46^\circ)$, evaluated to twelve places. Below $4.823^\circ$ the changes are not
classified beyond $\alpha_1$.}
\label{tab:changes}
\end{table}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rll@{\qquad}rll@{}}
\toprule
$\alpha$ & $E/\sin\alpha$ & $E$ & $\alpha$ & $E/\sin\alpha$ & $E$\\
\midrule
$60$ & $2$ & $\sqrt3$ & $8.05$ & $2.2209638468$ & $0.3110176023$\\
$50$ & $2.0395389$ & $1.562377438849$ & $6.4$ & $2.23174464168916$ & $0.248770192166$\\
$45$ & $2.0544215$ & $1.452695351850$ & $5.9$ & $2.235228716798$ & $0.229764830099$ \\
$40$ & $2.0696755$ & $1.330361755346$ & $4.823$ & $2.243145677138547$ & $0.188598875754775$\\
$35$ & $2.0822733$ & $1.194342923248$ & $4.7$ & $2.244039765411451$ & $0.183873271684321$ \\
$30$ & $2.0705524$ & $\sqrt6-\sqrt2$ & $3.5$ & $2.252622038117512$ & $0.137519285551107$\\
$20$ & $2.1283555$ & $0.727940468532$ & $1$ & $2.270873632122459$ & $0.039632209595511$\\
$10$ & $2.2067558$ & $0.383199129812$ & $0.1$ & $2.277545203005660$ & $0.003975064247421$\\
\bottomrule
\end{tabular}
\caption{Sample values (side one). The left column pair and the values at $8.05^\circ$, $6.4^\circ$ and $5.9^\circ$ come
from the certified output of the first certificates; the last four rows from formula~\eqref{eq:E}.}
\label{tab:values}
\end{table}

\paragraph{Special values.} At $60^\circ$ the formula gives $\sqrt3$, the long diagonal, matching the fat case. At
$30^\circ$ the V has arms $\sec15^\circ$ and $E=\sqrt6-\sqrt2$, Amano's value~\cite{Amano}. At $45^\circ$,
$E=1.452695351850\ldots$. As $\alpha\to0$, $M(\alpha)$ tends to $2.278291641440\ldots$, the escape length of the
strip of width one~\cite{Zalgaller}; formula~\eqref{eq:E} gives $2.278291641440437536$ at $10^{-15}$ degrees.

\section{The method}\label{sec:method}

\subsection{Escape as a packing of bad directions}

Measure lengths in width units. The rhombus is then the intersection of two strips of width one whose unit normals
differ by $a$. Because the two normals are independent, the offsets of the strips can be chosen independently by
translating. Call a direction $t$ \emph{good} for a curve if the curve's projection on $u_t$ has length at least one,
and \emph{bad} otherwise. The good set is closed and $\pi$-periodic. A curve fits in the open rhombus under some direct
motion exactly when some pair of directions $t,t+a$ are both bad. So a curve escapes if and only if no two bad
directions differ by $a$ modulo $\pi$. A reflection of the rhombus in a diagonal is a symmetry, so a fit by an
orientation-reversing motion gives one by a direct motion, and the two conventions agree. Consequences used throughout:
each open component of the bad set has length at most $a$, its translates by $\pm a$ are good, and their endpoints are
good by closedness. A good direction that is a limit of bad ones is therefore the middle of a good \emph{triple}
$t-a,t,t+a$. Every closed interval of length $a$ contains a \emph{pair start} $w$ with $w$ and $w+a$ both good.

\subsection{Lower bounds}

Parametrise a competitor by arclength and let $B$ be its displacement. Put $H(t)=\int(\gamma'(s)\cdot u_t)_+\,ds$, the
positive variation of the projection on $u_t$. When $B\cdot u_t\ge0$ the positive variation dominates the negative
variation, hence dominates the range; so $H(t)\ge1$ at every good $t$ with $B\cdot u_t\ge0$. Orient $B$ to the right.
If the vertical is good set $b'=\pi/2$; otherwise recentre the bad component containing the vertical on the
vertical, with endpoints $b'$ and $\pi-b'$. Since that component has length at most $a$, $b\le b'\le\pi/2$, the axis
moves by at most $\pi/2-b'$, and $H\ge1$ at every good direction of $[-b',b']$, including $\pm b'$.

Let $\mu$ be a finite positive measure on good directions of $[-b',b']$ and suppose every prefix and every suffix of
its atoms and densities, taken in angular order, has vector sum $\int u_t\,d\mu$ of norm at most $c$. For a unit
velocity $e$, the directions with $e\cdot u_t>0$ form a prefix, a suffix, everything or nothing, up to zeros, because the
span is at most $\pi$. Hence $\int(e\cdot u_t)_+\,d\mu\le c$, and integrating $H$ against $\mu$ gives
\[
 \text{length}\ \ge\ \frac{\|\mu\|}{c}.
\]
Measures are built with formal outside atoms at $\pm b$; moving them to $\pm b'$ only spreads directions apart, which
cannot increase any subset norm (the squared norm is a double sum of cosines of angular distances). The two sides
$t>0$ and $t<0$ can use different constructions, and the argument makes no assumption of symmetry, convexity or
polygonality of the competitor. For a measure of finitely many atoms this is Amano's Lemma~4~\cite{Amano} read
through the support function of the polygon. The ledger condition of Temerev and Doria~\cite{TD} is the analogous
condition with the contacts ordered in time rather than by angle.

\subsection{Upper bounds and matching}

Each upper bound is a path made of straight links and arcs of the unit circle. Above $4.823^\circ$ it is drawn from the
right end of a horizontal base to the top $T$ and completed by reflection in the perpendicular bisector of the
base. Below $\alpha_{10}$ that bisector passes through $T$; above it a horizontal join of positive length runs from
$T$ to its mirror image, and the two ends are $(\pm\Delta/2,0)$ in the coordinates of Section~\ref{sec:large}. The
path is traversed from its left end to its right end, which is the order the matching argument uses. Below
$4.823^\circ$ the two sides may carry different lists, and the path is the chain of rh6.md built from both sides
separately. Its escape is checked by listing which link covers which directions: a vector $I(z,w)$, or any point whose
projection is one at two directions less than $\pi$ apart, covers the whole interval between them; the unit arc from
$u_s$ to $u_r$ covers $[s,r]$; the base covers $[-\rho,\rho]$ when $2X\cos\rho=1$. The possible bad directions are then
a few open intervals of length at most $a$, separated by at least $a$, and the escape criterion holds. The matching
measure puts its atoms and densities at the contact directions of the path: at every direction carrying mass the path's
positive variation is exactly one, and at every tangent direction of the path the kernel $\int(e\cdot u_t)_+\,d\mu$ is
exactly one, so integrating in either order gives mass equal to length.

\subsection{Reaching every competitor}

A competitor's good set is not known. Each proof therefore lists the possible \emph{rows}: finite lists of
directions that are certainly good, derived from the packing facts above (for example, the last pair start in an
interval and the first good direction after a bad one). The two sides take rows independently. For every pair of rows
and every parameter value, a measure on the listed directions must prove the claimed length. Near the optimal
configuration this is an analytic argument (a local measure whose mass is stationary at the optimum and convex
around it); elsewhere it is an \emph{interpolation certificate}: integer weights at the corners of boxes in
(angle, row parameters), interpolated multilinearly, with an explicit bound
$\frac18\sum_{i,j}(2J_{ij}D_{ij}+W_iD_{ij}^2)$ on the interpolation error of the weighted direction vectors, where $D_{ij}$ and $J_{ij}$ are
the edge changes of the $i$th direction and weight along coordinate $j$ and $W_i$ the largest corner weight. Where
the target length varies across the box, its own curvature allowance is added (rh2.md, Section~5; rh3.md; rh5.md). A
box is accepted when the smallest corner margin exceeds the total and otherwise bisected.

\section{The ranges}\label{sec:ranges}

\subsection{From $30^\circ$ to $60^\circ$}\label{sec:large}

Put $h=a/2$, $p=b-a$. On $[\alpha_{8},60^\circ]$, for $0\le x\le\pi/6$ let
\begin{equation}\label{eq:r1arc}
 \begin{gathered}
 d=(p-x)_+,\quad y=x+2d,\quad \cos(b-\bar a)=2S\sin x,\\
 \Delta=\frac{2\cos d-1}{\cos x},\quad X=C+S\tan\frac{b-\bar a}2,\quad F(x)=2X-\Delta,
 \end{gathered}
\end{equation}
where $\bar a=b-\arccos(2S\sin x)$, and take the largest $x$ with $F(x)\ge0$. Then
$M=2(2\sin d+\bar a-y+\cos\bar a/S)$. The path goes from $(\Delta/2,0)$ along $n_x$ to
$P+u_y-\tan(d/2)n_y$ with $P=(-\Delta/2,0)$, to $P+u_y$, round the unit circle about $P$ to $P+u_{\bar a}$, and to
$T=P+u_{\bar a}+\tan\frac{b-\bar a}2n_{\bar a}$; a horizontal join to the reflection of $T$ has positive length only
when $x=30^\circ$. The matching measure has masses $2\sin d$ at $\pm p$, $\cos\bar a/S$ at $\pm b$ and unit density on
$\pm[y,\bar a]$; its kernel is at most one. For competitors whose recentred gap $g=\pi-2b'$ is positive the measure is
shifted outwards, and for small $g$ two short measures on $\pm(b'-a),\pm b'$ give more than the claimed length.

On $[30^\circ,\alpha_{8}]$ put
\begin{equation}\label{eq:r1two}
 \tan d=\frac{-\cos(b+p)}{2\sin a+\sin(b+p)},\quad x=p-d,\quad y=p+d,\quad
 \begin{pmatrix}\sin(p+x)&2\sin y\cos p\\ \sin(b+x)&\sin(b+y)\end{pmatrix}\binom LR=\binom11 .
\end{equation}
The half path is $Q$, $Q+Ln_x$, $Q+Ln_x+Rn_y$, with $\Delta=2(L\sin x+R\sin y)$ and $Q=(\Delta/2,0)$; $\alpha_{8}$ is
where $Y=2\cos d-\Delta\cos x$ reaches one and the arc first appears. The two systems meet there, and the measure is
the same with an empty density.

\subsection{The equilateral V}

For $\alpha\le30^\circ$ take two sides of an equilateral triangle of side $\sec(\pi/6-a/2)$ with the third side
horizontal. Its three chords cover the directions within $\pi/6-a/2$ of $0,\pi/3,2\pi/3$; the three gaps have length
$a$ and are separated by $\pi/3-a\ge a$, so it escapes, and no shorter V does. (The same V is Amano's path at $30^\circ$~\cite{Amano}, and its strip analogue, two links at $120^\circ$, is one of Zalgaller's
first examples~\cite[p.~191]{Zalgaller}.) The lower bound on $[9.75^\circ,30^\circ]$
uses six directions, two pair starts in $[c-a,c]$ (one for each side, $c=28^\circ$, $28.5^\circ$, $30^\circ$ by band)
and the outside directions, with an equal-weight measure of mass $2\sec(\pi/6-a/2)$ near the equality cases and
interpolation certificates elsewhere. On $[\alpha_{6},9.75^\circ]$ the same V test appears as one of the row pairs
of the next range.

\subsection{The arc path, $[\alpha_{4},\alpha_{6}]$}

With $q,T=(X,Y)$ as in Section~2, $y=t+d$ and $e=\max(0,t-a-x)$, let
\begin{equation}\label{eq:F}
 F(t,d,x)=y-x+2(\sin e-e+\sin d-d)+X(2\sin x-\sin y)+Y\cos y ,
\end{equation}
and let $(v,d_0,w)$ be its stationary point in all three variables in the certified predictor box (rh2.md,
rh3.md). The path goes from $Q$ to $I(w+e,w+2e)$, to $u_{w+2e}$, round the unit circle to $u_{v-d_0}$, to
$u_{v-d_0}+\tan(d_0/2)n_{v-d_0}$, and to $T$, with $e=(v-a-w)_+$; when $e=0$ the first two points coincide with
$u_w$. The measure has mass $2\sin e$ at $w+e$, unit density on $[w+2e,v-d_0]$, mass $2\sin d_0$ at $v$, and two
atoms at $v+a$ and $b$ fixed by the vector sum. Its mass is $F$ at independent contacts $t$ on the two sides, strictly
convex in $t$, and stationary at $v$; this is the local argument. Rows derived from the last bad direction before a
fixed angle and the first after it (tables in rh2.md) reduce all other good sets to arc, V and interpolation tests.
At $\alpha_{6}$ the V and the arc path tie; at $\alpha_{4}$ the arc path ties the polygon of the next range, while the
arc still has positive length $0.0074^\circ$.

\subsection{Polygons, $[4.823^\circ,\alpha_{4}]$}

Let $J(t)=u_{t-a/2}/\cos(a/2)=I(t-a,t)$ and $P(t)=|J-Q|+|T-J|$, the four-link path $Q,J,T$ completed by reflection.
Its base covers $[-\rho,\rho]$ with $2X\cos\rho=1$, and the base test $B(t)=2X\cos(t-2a)-1\ge0$ says that the base
reaches $t-2a$, so the possible gaps are $(t-2a,t-a)$ and $(t,t+a)$. On $[\alpha_{3},\alpha_{4}]$ the optimum is the
stationary point $p$ of $P$, with $B(p)\ge0$ (equality only at $\alpha_3$). Below $\alpha_{3}$ the stationary polygon fails the base test and the optimum
is $P(f)$ at the root $f$ of $B(f)=0$. Below $\alpha_{2}$ the two gaps on each side move apart: with
$\rho=r$ free, put
\[
 \begin{gathered}
 X=\frac1{2\cos r},\qquad c=\frac{X-C}S,\qquad t=b-2\arctan c-a,\\
 G(r)=|I(r+a,t)-Q|+|u_b-cn_b-I(r+a,t)| ,
 \end{gathered}
\]
and take the stationary point of $G$ near $r=(18.305+.205(5.9-\alpha/D))D$. At $\alpha_{2}$ this point has $t-2a=r$ and
$G=P(f)$. The lower bounds use local measures with an extra base atom at a good direction found by searching left from
$t-2a$ (rh3.md, Section~7), and for $[4.823^\circ,5.9^\circ]$ a fixed vector $K$ shared by the two sides: each side's
measure is built to sum to $K$, which separates the prefix test into two one-sided tests with an error budget
(rh5.md, Sections~3 and~4). The local mass is stationary at the optimum with a positive definite Hessian on a certified
rectangle of contacts, certified through a closed form of the mass (rh5.md, Section~7).

\subsection{Small angles, $(0,4.823^\circ]$}\label{sec:small}

Below $4.823^\circ$ the number of gaps per side is no longer bounded, and the proof changes character (rh6.md). It
applies for all $0<a\le0.085$ (about $4.87^\circ$), overlapping the previous range.

\emph{Localisation.} A competitor is first replaced by an inscribed polygon of no greater length, whose projection
ranges are within twice the uniform error, so that a dilation tending to one restores escape. Velocities pointing left
are then reflected in the vertical, which keeps the net height and weakly increases the positive variation on the
right semicircle, and only then are the velocities sorted by angle, as in Zalgaller's Lemma~1~\cite{Zalgaller}. The
resulting convex polygon has the same length, escapes, and has $H$ equal to its width on the right semicircle.
Comparing it with an explicit arc path of length below $2.30$ and integrating $H$ against its supports shows that,
for every competitor of smaller length, this polygon has displacement $B$ with $1.027<B_x<1.074$ and outside contact
vectors $X_i\in(.479,.566)$. In these terms the central quantities are, with $X_1=m+z$, $X_2=m-z$ and $h=C/S$,
\[
 \begin{gathered}
 \Lambda=2\sqrt{m^2+h^2z^2},\qquad s=\sqrt{\Lambda^2-1},\qquad r=\arctan s,\\
 \beta=-\arctan\frac{hz}m,\qquad q_i=\frac{X_i-C}S,\qquad y_i=b-2\arctan q_i ,
 \end{gathered}
\]
and on each side the free span $[r\pm\beta,y_i]$ has length $L_i>2a$.

\emph{Charges.} On a free span, a list of bad gaps of lengths at most $a$ separated by good bridges of length at least
$a$ costs a deficit in $\int H$ that is bounded by an explicit minimised cut charge built from
$c(z)=2(z-\sin z)$, the anchor charge $d-\sin d+s(1-\cos d)$ and a bridge interaction; arbitrary bad sets reduce to such
separated lists, and the bound is attained by a chain of links and unit arcs.

\emph{Spacing.} In a maximising list every gap is full except at most one; the number of gaps on a side is one of at most
five candidates; the exceptional gap or free bridge has at most seven positions; runs of equal bridges have equal cut
splits, given by an explicit half-angle formula. Writing $P_i$ for the charge of the chosen list on side $i$ in units of
$a^3$, the escape length is
\begin{equation}\label{eq:E}
 E(R_\alpha)=\min\ \sin a\Bigl[\,2(s-r)+\sum_{i=1}^2(q_i+y_i)-a^3(P_1+P_2)\Bigr],
\end{equation}
the minimum over a finite list of pairs of rows and, for each, the real roots in $(m,z)$ and at most four further unknowns
of the stationarity system~(G) of rh6.md. The size of the list is bounded independently of $a$. The rule that
selects real roots without genericity assumptions is a form of cylindrical algebraic
decomposition~\cite{Collins,ACM}; the reported evaluations need only isolated roots. The optimal path is the
chain attaining the chosen row pair. At $4.7^\circ$, for example, both sides have two full gaps with a short unit arc
between them, and $m=0.52590333195459\ldots$, $z=0$. Near $\alpha_{1}$ the four-link polygon ties a path of eight links
and two arcs; both branches are certified roots of their systems on the bracketing interval.

Because the number of gaps per side in the rows attaining~\eqref{eq:E} is of order $1/a$, it is unbounded as $a\to0$
(at $10^{-4}$ degrees the optimal path given by the formula has $91{,}355$ gaps per side), so the prescription changes
infinitely often. Uniqueness of the optimal path is not claimed. We do not classify these changes; at the sample
angles $4.8^\circ$ and $4.822^\circ$ the four-link polygon of the previous range is the winner, and the only certified
change is $\alpha_1$.

\section{Verification}\label{sec:verify}

\subsection{The first certificates}

The formulas, paths, measures, row tables and first certificates were produced in five rounds by one model (see the
declaration), each round working from the previous reports and proving its own range. Every root is enclosed by interval
Newton or Krawczyk tests on small angle cells and selected by uniqueness in a stated predictor box; every row pair is
covered by local arguments or interpolation boxes checked in Arb ball arithmetic. Each transition is the unique zero,
in a rational bracket, of a function with certified derivative sign. The round-6 formula rests on a hand proof and five
uniform inequality programs (polynomial bounds at $a=0.085$ and monotonicity in $a$; the fifth gives the bound on the
list size), with a certified global exclusion at each sample angle and at the switch $\alpha_{1}$.

\subsection{An independent second check}

Each range was checked a second time by code written from the proof text alone, sharing no code with the first
certificates; the integer weight files were used only as data.
\begin{itemize}
\item $[9.75^\circ,30^\circ]$: the six-direction certificate recertified box by box (the same counts as the first:
  $96+2224$, $265+4034$, $81+334$ boxes in the three bands, all $14{,}063$ corners used).
\item $[30^\circ,60^\circ]$: the roots, the three transitions and all sign conditions recertified on $700+2400$ angle
  cells; the paths, the measure and the small-gap cases checked at high precision.
\item $[8.05^\circ,9.75^\circ]$: the arc root by an independent Krawczyk test on 1601 cells, the path conditions, the
  local measure, both transitions, the targets, and all 50 row-pair cubes of the interpolation certificates
  ($39{,}720$ interpolation boxes).
\item $[5.9^\circ,8.05^\circ]$: all 164 certificate cubes tiled ($49{,}112$ interpolation boxes), and the roots
  $p,f,p_W$ and the arc point, the three switches, the local bounds of both local sections on all contact ranges and
  branches, and the targets, on $2{,}740+7{,}830$ angle cells; the exhaustion of good sets checked by hand.
\item $[4.823^\circ,5.9^\circ]$: all 25 certificate files ($118{,}256$ interpolation boxes, $1{,}240$ local boxes;
  identical counts to the first), the root, the predictor errors, the second-derivative budget $0.4288<0.75$, and the
  local sign, order and positive-definiteness conditions on $2{,}767{,}416$ boxes.
\item $(0,4.823^\circ]$: the witness paths at six angles from $4.822^\circ$ to $0.1^\circ$ escape and have the stated
  length (and fail after shrinking by $10^{-9}$); the localisation inequality re-derived and its five affine tests certified on closed cells covering all of
  $0\le a\le0.085$ with independently chosen parameters; the rules of the charge functions checked by hand; every
  numerical inequality of the five uniform programs, reconciled assert by assert against them (about a hundred
scalar constants, the two-variable cluster
  inequality on $[0,1]^2$, the pressure inequality on its rectangle, and the derivative bounds behind the list size)
  recertified in Arb from the true functions $1-\cos$, $\sin$, $\tan$ on closed cells in $a$, not from polynomial
  surrogates;
  formula~\eqref{eq:E} at $4.7^\circ$ re-evaluated by a general maximisation of the cut charge over all lists, with no
  row structure assumed, agreeing to $4\times10^{-16}$; and two searches for a counterexample (linear programs over bad
  sets, and maximisation of the charge over arbitrary lists at five angles) finding nothing below the claimed value.
\end{itemize}
Every check was run against planted errors, stronger false versions of the claims it certifies; all were rejected.

The second check found three discrepancies in the text of the proofs, none in the mathematics: the atom order of the
round-2 certificates is stated backwards (the files reflect the second row), one printed Jacobian entry of the round-2
arc system omits a factor $S$ that the code has, and the sum-of-weights form of the round-5 local mass cannot be
enclosed tightly enough, so a closed form of it (also in rh5.md) is the one certified.

\emph{Status below $4.823^\circ$.} The numerical content of the round-6 proof is certified twice; its analytic steps
(localisation, the cut charges, the spacing and position theorems, the finite root rule) were checked by hand. The
certified global exclusions at the sample angles and at $\alpha_1$ were rerun, and the values of~\eqref{eq:E} at six
angles were reproduced by an independent evaluation, not re-certified.

\section*{Reproduction}

Everything is in the folder \path{bellman-forest-rhombi} of\\ \url{https://github.com/jvvk/mathematics}: the proof
sections \path{proofs/rh1.md} to \path{rh6.md} (round 4, a finiteness reduction, was superseded by rounds 5 and
6), the first certificates with their logs in \path{verify/certificates/RH*}, and the independent check with its
mutation suites in \path{verify/independent} (Python~3 with python-flint, mpmath, NumPy and SciPy).

\section*{Acknowledgement and use of AI}

The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra) found every formula, path and measure, wrote the
proof sections and the first certificates, in five rounds, and refereed the draft and the fixes. Anthropic's Claude
(Opus 5.5) wrote the independent check, found the three discrepancies reported in Section~\ref{sec:verify}, and
drafted the text. The author is responsible for the content.

\end{document}